\documentclass[10pt,letterpaper]{article}
\usepackage{bm}

\usepackage[redgreen,separate,tocdepth=1]{research}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\ad}{ad}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\bm{1}}
\newcommand{\ellmin}{\ell_{\min}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{\texorpdfstring{Quantum-Information Probes of Collapse Dynamics\\in Causal Fermion Systems}{Quantum-Information Probes of Collapse Dynamics in Causal Fermion Systems}}
\author{Benjamin Kaminsky}
\date{\today}
\paperemail{benkaminskymath@gmail.com}
\papermsc{Primary 81P15, 81S22; Secondary 81P40, 81P47, 81P73.}
\paperkeywords{causal fermion systems, objective collapse, decoherence, correlated noise, quantum error correction}
\paperabstract{What can a coherence experiment establish about the collapse mechanism proposed for causal fermion systems? We reduce the ordered double commutator in the equal-time statistical equation to Hermitian jumps given by time integrals of the spatial operators. For integrable even kernels this identity requires neither scalar factorization nor commutation at different lags. It also shows which temporal information the leading equation loses. We then compare ensemble visibility with the mean conditional variance of a binary pointer. A sharp bound shows that a common random linear evolution which reliably preserves both branches leaves a balanced superposition nearly maximally uncertain on individual realizations. We bound the change in the field law or conditional dynamics required to evade this obstruction. Finally, we characterize when processor measurements can bound macroscopic decoherence for an unknown positive covariance. A trapped-ion example constrains a differential spin coupling while leaving a common coupling invisible. The conclusions depend on the specified effective dynamics and its physical projection.}

\begin{document}
\makepaperfront
\section{Introduction}
\label{sec:intro}

A pair of ions can retain a phase for seconds even when each ion is sensitive to a fluctuating field. If the field shifts both ions equally, the states $\ket{01}$ and $\ket{10}$ acquire the same phase. Their coherence then says little about the strength of that field. A second ambiguity arises when the phase is lost. A random phase can erase the off-diagonal element of the statistical operator while every individual state remains a balanced superposition. These two ambiguities enter at different stages of any attempt to test objective collapse with a quantum processor.

Continuous spontaneous localization (CSL) gives a well-studied example of stochastic reduction \cite{Ghirardi1990,Bassi2003,Bassi2013,Bassi2023}. Its phenomenology includes loss of interference, diffusion and radiation searches \cite{Carlesso2022,Donadi2023,Majorana2022}. On superconducting circuits, Vischi et al.\ find a small direct effect on computational superpositions for the parameters they consider and investigate a separate contribution through quasiparticle production \cite{Vischi2022}. The distinction matters because different proposed mechanisms need not produce the same indirect signatures.

Finster, Kleiner and Paganini (FKP) derive an effective nonrelativistic collapse model from causal fermion systems (CFS) \cite{FinsterCollapse2024}. Finster and Paganini (FP) subsequently develop an equal-time description and argue that the probe energy is conserved in the statistical mean up to higher-order corrections \cite{FinsterNoHeating2025}. This gives a reason to study interference directly. The CFS literature also describes entangled states and limiting Fock-space dynamics for electromagnetic and non-Abelian fields \cite{FinsterEntangled2023,Dappiaggi2026,DappiaggiNonAbelian2026}. Those constructions leave open how the collapse sector couples to the two states chosen as a laboratory qubit.

We start with the ordered integral in FP, Eq.~(3.22). The terms at fixed times can have different operators in the two commutators. Integrating over their full domain resolves the resulting positivity question for a bounded, integrable class. In this class the leading dissipator depends only on the integrated operators. Theorem~\ref{thm:integrated} gives the reduction, including the Hamiltonian correction when evenness is relaxed. Appendix~\ref{app:normal} compares the normalization with FKP. Throughout, equation numbers in FP and FKP refer to the preprint versions specified in the bibliography.

The second question concerns what it would mean for a single run to select a branch. We use the mean conditional variance of a binary pointer, the quantity relevant to the variance arguments in FKP, Sec.~4.6, and FP, Sec.~3.6. Theorem~\ref{thm:branchtest} tests the consistency of this variance with the response to three possible preparations. It applies to a common ensemble of linear evolutions even if each realization has its own apparatus and readout. Whether the self-consistent CFS field supplies such an ensemble is a separate physical question.

Sections~\ref{sec:processor} and~\ref{sec:constraints} turn the integrated operators into testable quadratic forms. We give a recovery-dependent error rate and a numerical illustration using a published trapped-ion experiment. Theorem~\ref{thm:response} determines exactly when a set of such forms bounds an apparatus rate in a common finite-dimensional covariance model. This last step makes explicit which microscopic calculation would turn a processor constraint into a consistency test of collapse.

\section{The Equal-Time Collapse Generator}
\label{sec:cfs}

\subsection{The Ordered Integral}

We set $\hbar=c=1$ and absorb deterministic Hamiltonian corrections into $H_0$. In FP the wave function is transformed using a stochastic scalar product. We write $\rho$ for the statistical operator of the transformed wave function. Identifying its matrix elements with physical readouts requires a corresponding prescription for observables. In particular, FP use time strips free of the stochastic field at the endpoints of their energy and reduction arguments.

Let $\alpha=(k,a)$ label the independent real noise modes after covariance diagonalization. The symmetrized potential in FP, Eqs.~(3.19)--(3.21), has linear part
\begin{equation}
 \widetilde W_{\rm lin}(t)=
 \sum_\alpha\int_{\R} M_\alpha(t-t')\,W_\alpha((t+t')/2)\,\dd t',
 \qquad
 \EE W_\alpha(t)W_\beta(u)=\delta_{\alpha\beta}\delta(t-u).
 \label{eq:linear}
\end{equation}
Here $W$ denotes generalized white noise. The $M_\alpha$ in this expression already include the equal-time symmetrization. They need not coincide with the unsymmetrized factors of a two-time potential. For example, FP's Eq.~(3.20) includes free propagation. We take the leading term of FP, Proposition~3.3, as our input,
\begin{align}
 \dot\rho&=-i[H_0,\rho]-\sum_\alpha\mathcal T_\alpha(\rho),
 \label{eq:CFSmaster}\\
 \mathcal T_\alpha(X)
 &=\int_\R\dd s\int_0^\infty\dd\nu\,
     [M_\alpha(s),[M_\alpha(s-\nu),X]] .
 \label{eq:ordered}
\end{align}
The omitted term is written there as $O(\ellmin^2\|\mathcal B\|^3)\rho$, with $\mathcal B$ the stochastic background in their expansion. FKP report a relative $O(\ellmin\|\mathcal B\|)$ correction in Theorem~4.1. Neither notation supplies a uniform channel-norm bound for a driven register.

We work in a finite-dimensional ambient space, for example a specified finite-level model including leakage levels. We assume measurable Hermitian $M_\alpha$ with
\begin{equation}
 b_\alpha=\int_\R\|M_\alpha(s)\|_{\rm op}\,\dd s,\qquad
 \sum_\alpha b_\alpha^2<\infty .
 \label{eq:regular}
\end{equation}
For Eq.~\eqref{eq:linear} as a stochastic convolution we additionally require square integrability of the smearing functions. Equation~\eqref{eq:ordered} itself needs only \eqref{eq:regular}. A cutoff or invariant-sector argument is needed before applying this treatment to unbounded continuum operators. In the white-noise convention above $M_\alpha$ has units of time$^{-3/2}$ and its integral has units of time$^{-1/2}$.

\begin{theorem}[Reduction of the ordered kernel]
\label{thm:integrated}
Under \eqref{eq:regular}, define
\begin{equation}
 J_\alpha=\int_\R M_\alpha(s)\,\dd s,\qquad
 H_{\rm ord}=\frac{1}{2i}\sum_\alpha
       \int_{s>u}[M_\alpha(s),M_\alpha(u)]\,\dd s\,\dd u .
 \label{eq:J}
\end{equation}
Then $H_{\rm ord}$ is Hermitian and \eqref{eq:CFSmaster} is exactly
\begin{equation}
 \dot\rho=-i[H_0+H_{\rm ord},\rho]+\cD(\rho),\qquad
 \cD(X)=-\frac12\sum_\alpha[J_\alpha,[J_\alpha,X]].
 \label{eq:CFScompact}
\end{equation}
If $M_\alpha(-s)=M_\alpha(s)$ as stipulated following FP, Eq.~(3.21), then $H_{\rm ord}=0$ even when the operators at different lags do not commute.
\end{theorem}

\begin{proof}
Write $D_s=\ad_{M_\alpha(s)}$ for a single mode, where $\ad_A(X)=[A,X]$. The substitution $u=s-\nu$ makes the integration domain $s>u$ up to a null set. The bound $\|D_sD_u\|_{1\to1}\le4\|M_\alpha(s)\|_{\rm op}\|M_\alpha(u)\|_{\rm op}$ permits Fubini's theorem, interchange of variables and summation. Splitting the plane into its two triangles gives
\[
 2\int_{s>u}D_sD_u\,\dd s\,\dd u
 =\left(\int_\R D_s\,\dd s\right)^2+
    \int_{s>u}[D_s,D_u]\,\dd s\,\dd u.
\]
The Jacobi identity turns the last integrand into $\ad_{[M_\alpha(s),M_\alpha(u)]}$. Its inner commutator is anti-Hermitian, giving \eqref{eq:J} with the sign shown because $\mathcal T_\alpha$ is subtracted. For even kernels $(s,u)\mapsto(-u,-s)$ preserves the triangle and reverses the commutator.
\end{proof}

For a fixed $H_0$, the generator in \eqref{eq:CFScompact} has the standard completely positive, trace-preserving semigroup form \cite{GKS1976,Lindblad1976}. FP point out after Eq.~(3.25) that unrelated operators in a nested commutator can obstruct positivity. The two factors in \eqref{eq:ordered} are related by translation and integrated over a whole half-plane. For this displayed expression, positivity of the resulting evolution follows without a pointwise sign condition or scalar factorization. A cutoff in the $\nu$ integral, a second independent kernel or a state evaluated at a delayed time changes the argument. Distributional contact terms also require their own boundary prescription.

\subsection{What Survives the Time Integral}

In the factorized case $M_\alpha(s)=f_\alpha(s)N_\alpha$ with $f_\alpha$ real, one obtains $J_\alpha=(\int f_\alpha)N_\alpha$ and the coefficient of $-[N_\alpha,[N_\alpha,\cdot]]$ is $\lambda_\alpha=(\int f_\alpha)^2/2$. More generally, for any two families of even kernels with the same integrals and the same deterministic Hamiltonian, every experiment using the leading equation gives the same statistics. Indeed their propagators agree on each controlled interval, provided the controls leave the kernels unchanged. Composing with the same instruments then gives equal probabilities for each measurement record, including adaptive protocols. This statement concerns experiments described by those propagators and instruments. Access to the microscopic field record would add information.

For example, let $f$ be a smooth even pulse of unit integral, $f_\tau(s)=\tau^{-1}f(s/\tau)$ and $X,Z$ Pauli matrices. With a rate $\gamma>0$ take
\[
 M(s)=\sqrt\gamma\{f_\tau(s) Z+[f_\tau(s)-f_{2\tau}(s)] X\}.
\]
The lagged operators need not commute, yet $J=\sqrt\gamma Z$ for every $\tau$. Even a measured value of $\gamma$ cannot distinguish these widths in the leading equation. Conversely, any finite Hermitian jump family can formally be realized by $M_\alpha=f_\tau J_\alpha$. This converse describes the freedom of the effective parametrization. It does not establish which families the causal action admits. A width can still enter indirectly through the allowed values of $J_\alpha$, the Hamiltonian or higher-order terms.

\subsection{Restriction to a Register and the Cost of Leakage}
\label{sec:projection}

Let $P$ project onto the register, $P^\perp=I-P$, $A_\alpha=PJ_\alpha P$ on the register and $B_\alpha=P^\perp J_\alpha P$. For $\rho=P\rho P$, block multiplication gives
\begin{equation}
 P\cD(\rho)P=-\frac12\sum_\alpha[A_\alpha,[A_\alpha,\rho]]
             -\frac12\{K,\rho\},\qquad
 K=\sum_\alpha B_\alpha^\dagger B_\alpha .
 \label{eq:leakage}
\end{equation}
Thus the instantaneous loss of register probability is $\Tr(K\rho)$. This formula holds at a supported state and does not describe later return from leakage levels. For exact closure it suffices that every $B_\alpha=0$ and $P^\perp H(t)P=0$ for the total Hamiltonian, including controls. Conversely, closure for every register state forces $K=0$, hence every $B_\alpha=0$, and then forces Hamiltonian invariance. Projecting $M_\alpha(s)$ before forming the double commutator can discard precisely the term that detects leakage.

In a closed register we again use $J_\alpha$ for the restricted jumps. Approximate closure will require a quantitative error allowance in Sec.~\ref{sec:constraints}. In particular, an experiment conditioned on survival has a different normalization from the unconditional channel used here.

\section{Ensemble Coherence and Branch Selection}
\label{sec:branches}

\subsection{The Information in an Interference Experiment}

Suppose orthonormal branches $\ket u,\ket v$ are eigenvectors of every $J_\alpha$ and of $H(t)$ throughout an interrogation. Write their jump eigenvalues as $j_{\alpha u},j_{\alpha v}$. Equation~\eqref{eq:CFScompact} gives
\begin{equation}
 \rho_{uv}(T)=e^{-i\phi(T)-\Gamma_{uv}T}\rho_{uv}(0),\qquad
 \Gamma_{uv}=\frac12\sum_\alpha (j_{\alpha u}-j_{\alpha v})^2 .
 \label{eq:branchdecay}
\end{equation}
Each commutator contributes one eigenvalue difference and $\phi$ integrates the energy difference. For a balanced input the visibility $V=2|\rho_{uv}|$ is $e^{-\Gamma_{uv}T}$. The corresponding phase-corrected channel on this pair equals $(1-p)\mathrm{id}+p\,Z(\cdot)Z$ with $p=(1-V)/2$ and $Z=\ket u\bra u-\ket v\bra v$. Its normalized diamond distance from the identity is exactly $p$. The upper bound follows by convexity and the matching lower bound by using a balanced input, whose two possible outputs under $I$ and $Z$ are orthogonal. On a larger register the same test gives a lower bound.

For a binary pointer let $\Pi$ denote the projector onto outcome zero. At the readout time write $\rho_\omega$ for the normalized state on realization $\omega$, $\bar\rho=\EE\rho_\omega$, and define
\begin{equation}
 q_\omega=\Tr(\Pi\rho_\omega),\qquad
 R=4\,\EE[q_\omega(1-q_\omega)] .
 \label{eq:R}
\end{equation}
The residual $R$ is four times the mean trajectory variance of $\Pi$. It vanishes for definite outcomes and equals one when every realization remains balanced. It differs from the rescaled ensemble variance by $4\Var(q_\omega)$. A successful reduction for a balanced input also requires the correct outcome frequencies. A small $R$ by itself admits a deterministic bias.

For $\Pi\ket u=\ket u$ and $\Pi\ket v=0$, positivity of the two-dimensional principal minor implies
\begin{equation}
 V^2=4|\bar\rho_{uv}|^2
 \le 4\,\EE|(\rho_\omega)_{uv}|^2
 \le 4\,\EE[q_\omega(1-q_\omega)]=R .
 \label{eq:visibilityvariance}
\end{equation}
Equivalently, a target $R\le r$ requires $V\le\sqrt r$. This is sharp even for equal outcome frequencies. Mix pure states with a common relative phase and probabilities $q_\pm=(1\pm\sqrt{1-V^2})/2$ in equal proportions. The same $\bar\rho$ can instead be obtained from balanced states of phase zero or $\pi$ with weights $(1\pm V)/2$, giving $R=1$. The ensembles can be mixed to obtain every intermediate value. This construction compares ensembles for one preparation at one time. Requiring a single dynamics for several preparations imposes a stronger constraint.

\subsection{A Test with Three Input States}

Consider preparations $\ket0,\ket1$ and $\ket+=(\ket0+\ket1)/\sqrt2$ of a two-dimensional input. The branch labels include any system and apparatus degrees of freedom that distinguish the preparations. A fixed apparatus state can equally be absorbed into the evolution. For each field realization $\omega$ suppose that the probability of outcome zero before any final sampling is
\begin{equation}
 q_\omega(\psi)=\bra\psi F_\omega\ket\psi,\qquad
 0\le F_\omega\le I ,
 \label{eq:effect}
\end{equation}
with the same effect for the three inputs. For example, an input-independent channel $\Phi_\omega$ and binary pointer give $F_\omega=\Phi_\omega^\dagger(\Pi)$ restricted to the input pair. The effect can depend on the field. The law of the field is addressed separately below. For a general effect $q(1-q)$ refers to binary outcome uncertainty. A trajectory variance of a pointer is recovered for a projection on the output state.

\begin{theorem}[Branch stability and conditional variance]
\label{thm:branchtest}
Suppose \eqref{eq:effect} holds with a common probability law. Define the branch errors $e_0=\EE[1-q_\omega(0)]$, $e_1=\EE[q_\omega(1)]$ and let $R_+$ be given by \eqref{eq:R} for the balanced input. Then
\begin{equation}
 \boxed{\quad R_+\ \ge\ (1-e_0-e_1)^2 .\quad}
 \label{eq:stability}
\end{equation}
Equality is attainable for every symmetric error pair $e_0=e_1=e\in[0,1]$, including with mean balanced-input probability $1/2$.
\end{theorem}

\begin{proof}
Write $2F_\omega-I=tI+xX+yY+zZ$ in the input Pauli basis, omitting the realization index. Its eigenvalues lie in $[-1,1]$, so $|t|+\sqrt{x^2+y^2+z^2}\le1$. The triangle inequality in the plane gives
\[
 \sqrt{(t+x)^2+z^2}\le |t|+\sqrt{x^2+z^2}\le1 .
\]
Now $2q_\omega(+)-1=t+x$ and $q_\omega(0)-q_\omega(1)=z$. Thus $4q_\omega(+)(1-q_\omega(+))\ge z^2$ on each realization. Averaging and using $\EE[z^2]\ge(\EE z)^2$ proves \eqref{eq:stability}. For equality choose $t=y=0$, $z=1-2e$ and $x=\pm\sqrt{1-z^2}$ with equal probabilities. These effects are projections.
\end{proof}

For branch errors of at most one percent each, \eqref{eq:stability} gives $R_+\ge0.9604$ even if ensemble visibility has vanished. In the limit of perfectly preserved branches, almost every effect agrees with the ideal pointer on the pair and $R_+=1$. This is a quantitative form of the linearity obstruction in the measurement problem \cite{BassiGhirardi2000}. There is no assumption of locality, weak noise or short duration.

One can allow different probability laws $\mu_i$ for the three inputs on a common field space. Keep the effects fixed as functions of the field and measure $e_i$ under the corresponding branch law. With $d_i=\sup_A|\mu_+(A)-\mu_i(A)|$ and $[x]_+=\max(x,0)$,
\begin{equation}
 R_+\ \ge\ [1-e_0-e_1-d_0-d_1]_+^2 .
 \label{eq:tv}
\end{equation}
Indeed the mean of each $[0,1]$-valued error changes by at most $d_i$ on replacing its law by $\mu_+$. Apply the theorem under $\mu_+$ and use the positive part when the resulting lower bound on $\EE z$ is negative. Consequently $R_+\le r$ requires $d_0+d_1\ge 1-e_0-e_1-\sqrt r$ whenever the right side is positive. The distances concern the specified microscopic laws. Tomography of the average output does not determine them.

\subsection{How Much Must the Conditional Dynamics Change?}
\label{sec:feedback}

A change in the field law is only one way to depart from the common-effect hypothesis. A nonlinear evolution can change the propagator itself. Consider the case in which each preparation $i=0,1,+$ determines a random evolution, linear once its realized coefficients are frozen. Denote its pulled-back pointer by $F_i$, a random effect on the same input pair. Only the probability $\bra i F_i\ket i$ is used for the actual preparation. The comparisons below require a well-defined extension of each frozen propagator to the other inputs.

\begin{corollary}[Input-dependent evolutions]
\label{cor:feedback}
For $i=0,1$ let $\Delta_i$ be the infimum of $\EE\|F_+-F_i\|_{\rm op}$ over all couplings of the two marginal effect laws. With the observed errors defined for their respective preparations,
\begin{equation}
  \Delta_0+\Delta_1\ \ge\ [1-e_0-e_1-\sqrt{R_+}]_+ .
  \label{eq:feedback}
\end{equation}
\end{corollary}
\begin{proof}
Use the law of $F_+$ as a hypothetical common law in Theorem~\ref{thm:branchtest}. Each hypothetical branch error differs from its actual value by at most $\EE\|F_+-F_i\|_{\rm op}$ under any coupling, since the difference of the two probabilities is a diagonal matrix element. Take the infimum for each branch separately. The balanced preparation is unchanged.
\end{proof}

For a common pointer $\Pi$ and frozen unitary propagators $U_i$ generated on a common finite-dimensional space by $H_i(t)$, this gives an integrated test of the feedback. Under any pairing of the random histories,
\begin{equation}
 \Delta_i\le \EE\int_0^T
       \inf_{c\in\R}\|H_+(t)-H_i(t)-cI\|_{\rm op}\,\dd t .
 \label{eq:feedbackH}
\end{equation}
To see this, differentiate $U_+^\dagger(t)U_i(t)$, allowing an arbitrary scalar phase on one propagator. Its distance from $I$ at the endpoint is bounded by the time integral on the right for that history, with the minimizing $c$ given by the midpoint of the extreme eigenvalues. For any unit input, the difference of pointer probabilities is bounded by the trace distance of the two pure outputs, hence by their vector distance after this phase choice. Taking the supremum over the input pair and averaging proves the estimate. The argument allows a common initial isometry into a larger apparatus space.

For instance, if both branch errors are at most $0.01$ and the target is $R_+\le0.01$, the two expected integrals in \eqref{eq:feedbackH} must sum to at least $0.88$ in units with $\hbar=1$. This is a necessary size of the change in conditional dynamics over the full measurement interval. A small instantaneous difference can accumulate, and a large difference need not localize the pointer. The comparison concerns frozen, preparation-dependent histories and cannot be inferred from the unconditional master equation.

\subsection{Application to the CFS Reduction Argument}

FP, Eqs.~(3.9)--(3.11), give a transformed Schr\"odinger evolution with a symmetric Hamiltonian. In the endpoint setting of their Sec.~3.6, fix the entire field history and suppose the resulting propagator $U_\omega$ is linear and isometric on the input pair. With a common physical pointer the effect is the compression of $U_\omega^\dagger\Pi U_\omega$. Even a field-dependent change of representation preserves this argument if it yields a common effect for each fixed field. For an externally prescribed Gaussian background with a common law, \eqref{eq:stability} then applies. A negative contribution to a variance derivative, such as the term in FP, Eq.~(3.33), cannot alone establish near-complete reduction with stable branches under these assumptions. The test concerns the total change between endpoints.

There are two reasons to keep this conclusion conditional. First, FKP, Sec.~4.9, explicitly discuss the dependence of the potential on the many-particle state. A self-consistent calculation could change the field law or the map for a fixed underlying realization. Equation~\eqref{eq:tv} covers the former case with common effects. Equations~\eqref{eq:feedback}--\eqref{eq:feedbackH} give a test for the latter when freezing the field defines the required propagators. Second, a normalized update conditioned on a measurement record generally depends nonlinearly on the input, even when averaging the records gives a linear master equation. Such an update need not satisfy \eqref{eq:effect}. Sampling an outcome from $q_\omega$ and replacing the state by its eigenbranch would also introduce an extra reduction step.

The relevant question for CFS is therefore concrete. For the two localized branches and their superposition, which field histories are sampled, with which probabilities, and which endpoint map takes each preparation to the physical pointer? Equations~\eqref{eq:visibilityvariance} and \eqref{eq:stability} constrain different parts of that calculation. The former uses only positivity. The latter tests the additional hypothesis of a common linear description of individual runs. A small remainder for the ensemble generator in \eqref{eq:CFSmaster} cannot be substituted for a bound on \eqref{eq:feedbackH}.

\section{Coherence and Error Correction on a Register}
\label{sec:processor}

\subsection{Purity, Protected Information and Energy}

A processor probes the statistical dynamics without access to the individual field histories. For the closed register of Sec.~\ref{sec:projection} define the Hilbert--Schmidt form
\begin{equation}
 \cE(X)=-\Tr(X^\dagger\cD(X))
       =\tfrac12\sum_\alpha\norm{[J_\alpha,X]}_{\HS}^2 .
 \label{eq:dirichlet}
\end{equation}
The equality follows by moving one commutator across the trace. Since $\Tr(\rho[H(t),\rho])=0$, a state evolving under \eqref{eq:CFScompact} with any register Hamiltonian satisfies
\begin{equation}
 \frac{\dd}{\dd t}\Tr\rho^2=-2\cE(\rho),\qquad
 \left.\frac{\dd}{\dd t}\Tr\rho^2\right|_{\rho=\ket\psi\bra\psi}
 =-2\sum_\alpha\Var_\psi(J_\alpha).
 \label{eq:purity}
\end{equation}
In the second identity $\|[J,\rho]\|_{\HS}^2=2(\langle J^2\rangle-\langle J\rangle^2)$. A control may move a state into a sector of smaller variance. It cannot reverse accumulated purity loss by adding a term of opposite sign to \eqref{eq:purity}. Here we assume that driving adds $H(t)$ while leaving the jumps fixed. In stochastic Hamiltonian models a control can itself change the effective dissipator \cite{Avron2015}.

Equation~\eqref{eq:dirichlet} identifies $\ker\cD$ with the commutant of the unital $*$-algebra generated by the $J_\alpha$. Indeed, vanishing of the left side forces each commutator to vanish, and the converse follows by substitution. In finite dimensions the algebra decomposes, up to a unitary, as $\bigoplus_b(I_{m_b}\otimes M_{n_b})$ with commutant $\bigoplus_b(M_{m_b}\otimes I_{n_b})$ \cite{ChoiKribs2006}. A multiplicity $m_b\ge2$ permits passive storage of a qubit, provided the Hamiltonian respects the protected subsystem. A commutative fixed algebra alone stores classical labels.

For a time-independent total register Hamiltonian $H$, the mean energy obeys
\[
 \frac{\dd}{\dd t}\Tr(H\rho)=\Tr(\rho\,\cD(H)).
\]
Conservation for all initial states is equivalent to $\cD(H)=0$, hence to $[J_\alpha,H]=0$ for every $\alpha$. For example, $H=\omega Z/2$ and $J=\sqrt\gamma Z$ conserve energy while the transverse visibility decays at rate $2\gamma$. A quantitative version follows if $\|\cD(H)\|_{\rm op}\le\delta$. For any scalar $c$ and any gap threshold $\Delta>0$, in an energy eigenbasis,
\begin{equation}
 \sum_\alpha\sum_{|E_a-E_b|\ge\Delta}|(J_\alpha)_{ab}|^2
 \le \frac{2\delta}{\Delta^2}\,\|H-cI\|_1 .
 \label{eq:energy}
\end{equation}
Indeed $\cE(H)=-\Tr((H-cI)\cD(H))$ and each indicated squared matrix element carries a weight of at least $\Delta^2/2$ in the form. Diagonal contrasts are unconstrained. This all-input drift estimate is stronger than an endpoint statement for a particular probe. FP, Theorem~3.4, uses a different energy interpolation and a stochastic scalar product. Their Sec.~4 also distinguishes diffusion from heating for the Dirac Hamiltonian. Neither an all-input bound of the form \eqref{eq:energy} nor the absence of every indirect channel follows automatically.

\subsection{Correlated Dephasing and What the Pair Tests Measure}
\label{sec:qubits}

Assume a static one-body dephasing reduction in the interrogation basis,
\begin{equation}
 J_\alpha=c_\alpha I+\sum_{i=1}^n z_{\alpha i}Z_i,\qquad
 C_{ij}=\sum_\alpha z_{\alpha i}z_{\alpha j},\qquad
 \cD_Z(\rho)=-\tfrac12\sum_{ij}C_{ij}[Z_i,[Z_j,\rho]] .
 \label{eq:Cmatrix}
\end{equation}
The coefficients are real and $C$ is positive semidefinite since $v^{\mathsf T}Cv=\sum_\alpha(z_\alpha^{\mathsf T}v)^2$. Here $z_\alpha$ already includes the jump amplitude. For basis strings $x,y$ set $d_i=(-1)^{x_i}-(-1)^{y_i}$. With a diagonal Hamiltonian, the contrast in \eqref{eq:branchdecay} is $z_\alpha^{\mathsf T}d$, so
\begin{equation}
 \Gamma(x,y)=\tfrac12 d^{\mathsf T}Cd,\qquad
 V_{\rm GHZ}(T)=\exp(-2T\,\one^{\mathsf T}C\one).
 \label{eq:GHZ}
\end{equation}
For a single flipped bit and for the pairs $(00,11)$ and $(01,10)$ with other bits held fixed one obtains
\begin{align}
 \Gamma_i&=2C_{ii},&
 \Gamma_{ij}^{\pm}&=2(C_{ii}+C_{jj}\pm2C_{ij}),\nonumber\\
 C_{ij}&=(\Gamma_{ij}^+-\Gamma_{ij}^-)/8,&
 \Gamma_{ij}^++\Gamma_{ij}^-&=2(\Gamma_i+\Gamma_j).
 \label{eq:Creconstruct}
\end{align}
A single pair rate suffices given the diagonal. Measuring both tests the assumed model. For example, a jump $\sqrt\gamma Z_iZ_j$ adds $2\gamma$ to each of the single-flip rates and zero to both pair rates. Changing spectator states can expose additional terms. Bell-state comparisons and more economical schemes for sparse correlated noise have been studied independently \cite{Boter2020,Seif2021}. These measurements reconstruct total dephasing under the specified assumptions. They do not separate its sources.

For a sequence $C=C^{(n)}$ the rate obeys
\begin{equation}
 0\le\Gamma_{\rm GHZ}\le 2n\max_i\sum_j|C_{ij}|,\qquad
 \frac{\Gamma_{\rm GHZ}}{2n^2}
   =\norm{\frac1n\sum_{i=1}^n\mathbf z_i}_{2}^{2},
 \qquad \mathbf z_i=(z_{\alpha i})_\alpha .
 \label{eq:finitebound}
\end{equation}
The first bound is the triangle inequality. The second identity is the Gram expansion. Uniformly summable rows give at most extensive decay, as for bounded finite-range couplings at bounded site density. For uniformly bounded diagonals, quadratic growth in the sense of $\Theta(n^2)$ is equivalent to the mean coupling vector having norm bounded away from zero for all sufficiently large $n$. In particular the mean off-diagonal covariance must stay positive in that sense. Without a bound on individual rates even $C=nI$ gives quadratic decay. Conversely $C=\gamma ss^{\mathsf T}$ with balanced signs $s_i=\pm1$ has absolute row sums $n\gamma$ and zero uniform GHZ rate. A cat with $d=2s$ detects that same component at rate $2\gamma n^2$. Trapped-ion observations of correlated dephasing illustrate the importance of the choice of branches \cite{Monz2011}. The temporal scale $\ellmin$ alone implies no spatial row bound.

\subsection{A Logical Error Rate for a Specified Recovery}
\label{sec:qec}

Let $V_L\colon\mathbb C^d\to\cH_Q$ be an encoding isometry, $\mathcal V(\rho)=V_L\rho V_L^\dagger$ and $\cR$ a fixed trace-preserving recovery to the $d$-dimensional logical system with Kraus operators $R_a$. Assume $\cR\mathcal V=\mathrm{id}$. Denote the entanglement fidelity for the maximally mixed logical input by $F_e$ and the traceless part of a $d\times d$ matrix by $D^\circ=D-\Tr(D)I/d$.

\begin{proposition}[Recovered infidelity slope]
\label{prop:slope}
For a time-independent bounded generator $\cL$ in \eqref{eq:CFScompact},
\begin{equation}
 1-F_e(\cR e^{t\cL}\mathcal V)
  =t\,s_{\cR}+O(t^2),\qquad
 s_{\cR}=\frac1d\sum_{a,\alpha}
       \norm{(R_a J_\alpha V_L)^\circ}_{\HS}^2 .
 \label{eq:slope}
\end{equation}
In particular, independent noise generators contribute nonnegative slopes that add for this recovery.
\end{proposition}
\begin{proof}
For Kraus matrices $D_b$ of a logical channel, $F_e=d^{-2}\sum_b|\Tr D_b|^2$ by evaluating the channel on half of a maximally entangled pair \cite{Schumacher1996}. Trace preservation gives $1-F_e=d^{-1}\sum_b\|D_b^\circ\|_{\HS}^2$. To first order one may use
\[
 E_0=I-t\left(iH+\tfrac12\sum_\alpha J_\alpha^2\right),\qquad
 E_\alpha=\sqrt{t}\,J_\alpha .
\]
These matrices reproduce both the channel and trace preservation up to $O(t^2)$ by expansion. The zero-time identity implies $(R_aV_L)^\circ=0$ for every $a$ by the same fidelity formula. Thus the squared traceless contribution of $R_a E_0V_L$ is $O(t^2)$. The other terms give \eqref{eq:slope}. The argument extends to general jumps by replacing $J_\alpha^2$ in $E_0$ with $J_\alpha^\dagger J_\alpha$.
\end{proof}

A recovery with $s_{\cR}=0$ exists precisely when, for $E,F\in\{I,J_\alpha\}$,
\begin{equation}
 V_L^\dagger E^\dagger F V_L=\beta_{EF} I_d .
 \label{eq:KL}
\end{equation}
Indeed, a vanishing slope makes every $R_aEV_L$ scalar, and inserting $\sum_a R_a^\dagger R_a=I$ gives necessity. For sufficiency the Knill--Laflamme construction corrects the span in \eqref{eq:KL} \cite{KnillLaflamme1997}. Diagonalizing its Gram matrix gives orthogonal isometric copies of the code for the nonzero eigenvalues. Measuring the copy and undoing its isometry makes every corrected error scalar. An arbitrary trace-preserving extension handles the unused subspace. Finite register dimension makes the linear span finite-dimensional even for countably many jumps. This is the perturbative setting of \cite{Beny2011}. The span need not be closed under products.

For example, a three-qubit phase-flip code with codewords $\ket{+++}$ and $\ket{---}$ corrects the span of $I,Z_1,Z_2,Z_3$. Its four syndrome spaces are orthogonal. A collective jump proportional to $\sum_i Z_i$ therefore has zero recovered slope, although it dephases an unencoded GHZ state quadratically in register size. A jump proportional to $Z_1 Z_2 Z_3$ acts as logical $X$ and violates \eqref{eq:KL}. Finite-time errors, imperfect recovery and correlations between cycles require further assumptions. Threshold results for particular local and long-range noise models \cite{Terhal2005,Aharonov2006} do not follow from a first-order condition.

\section{Experimental Bounds and Compatibility}
\label{sec:constraints}

\subsection{From a Measured Contrast to a Rate}

Let $v$ be a lower bound on the physical visibility $2|\rho_{uv}(T)|$ in an unconditioned preparation, with $T>0$. An exponential CFS component with rate $\Gamma_{\rm Q}$ gives an upper envelope $e^{-\Gamma_{\rm Q}T}$ when the initial visibility is at most one and the remaining noise independently attenuates this same coherence. In the additive Markovian dephasing model the corresponding matrix inequality is $0\preceq C_{\rm CFS}\preceq C_{\rm total}$. Individual off-diagonal entries need not be ordered. The additional attenuation need not be exponential. If the envelope is justified only up to an additive discrepancy $\epsilon_{\rm Q}$, then
\begin{equation}
 v\le e^{-\Gamma_{\rm Q}T}+\epsilon_{\rm Q}
 \quad\Longrightarrow\quad
 \Gamma_{\rm Q}\le b=\frac{-\log(v-\epsilon_{\rm Q})}{T}
 \quad (0<v-\epsilon_{\rm Q}\le1).
 \label{eq:directbound}
\end{equation}
When $v\le\epsilon_{\rm Q}$ there is no finite bound of this form. A statistical use requires a one-sided lower confidence bound on $v$, with simultaneous coverage for multiple tests. A fitted lifetime for a nonexponential envelope does not by itself give such a bound. Population transfer into the coherence, correlated cancellation, selection on a successful outcome and changes of basis during storage all require modeling.

There is a useful way to propagate a known discrepancy. Let $\rho(t)$ be an absolutely continuous physical state on a common ambient space and let $\sigma(t)$ solve a reference time-local equation with propagators $\Phi(t,s)$ that are completely positive and trace preserving. Set $D(t)=\dot\rho(t)-\cL_t\rho(t)$ for the reference generator $\cL_t$. Variation of constants and trace-norm contractivity on Hermitian inputs give
\begin{equation}
 \norm{\rho(T)-\sigma(T)}_1
 \le\norm{\rho(0)-\sigma(0)}_1+\int_0^T\norm{D(t)}_1\,\dd t .
 \label{eq:residual}
\end{equation}
Indeed the difference is the propagated initial error plus $\int_0^T\Phi(T,t)D(t)\,\dd t$. Visibility is the maximum expectation of the norm-one operators $e^{i\theta}\ket u\bra v+\mathrm{h.c.}$, so the right side also bounds the visibility error. This estimate can be used even if the actual state has memory. It requires a bound on the residual along that state, including any discarded levels. In particular a constant residual ceiling $\delta$ costs $\delta T$ in \eqref{eq:directbound}, in addition to preparation and readout uncertainties. A microscopic expansion parameter alone does not give $\delta$. Appendix~\ref{app:memory} gives a sharper duration dependence for a restricted Gaussian model.

\subsection{An Ion-Pair Constraint and Its Blind Direction}
\label{sec:ions}

H\"affner et al.\ \cite{Haffner2005} stored a superposition of $\ket{01}$ and $\ket{10}$ in the two $S_{1/2}$ ground-state Zeeman levels of two $^{40}\mathrm{Ca}^+$ ions. For these states their Fig.~3 plots $F_{\min}=2|\rho_{01,10}|$. The plotted estimate at $20\,\mathrm{s}$ exceeds $1/2$. Using only this threshold as an illustrative input to \eqref{eq:directbound}, with zero additional discrepancy, gives
\begin{equation}
 \Gamma^-_{12}\le\frac{\log 2}{20\,\mathrm{s}}
       \simeq 3.47\times10^{-2}\,\mathrm{s}^{-1},\qquad
 \sum_\alpha (z_{\alpha1}-z_{\alpha2})^2
       \le\frac{\log 2}{40\,\mathrm{s}}
       \simeq 1.73\times10^{-2}\,\mathrm{s}^{-1}.
 \label{eq:ionbound}
\end{equation}
Here and below the rates bounded are the putative additional contribution. The experimental paper reports a Gaussian fit. We have used one absolute visibility, without imposing an exponential fit on the measured decay. Equation~\eqref{eq:ionbound} is a sensitivity estimate conditional on a true visibility of at least $1/2$ and the attenuation model. It is not a confidence bound from the original counts.

To see what matrix elements this estimate tests, assume a one-body lift of the integrated field to the two ions. In a nonrelativistic single-valence-electron approximation take a common normalized orbital $\varphi_i$ for both spin projections of ion $i$. Treat closed shells as spectators and neglect intersite orbital overlap. For a one-particle integrated operator $j_\alpha$ with spin blocks $j_{\alpha,ss'}$, the projected $2\times2$ block and its diagonal contrast are
\begin{equation}
 (h_{\alpha i})_{ss'}=
 \langle\varphi_i,j_{\alpha,ss'}\varphi_i\rangle,\qquad
 z_{\alpha i}=\tfrac12\langle\varphi_i,
     (j_{\alpha,\uparrow\uparrow}-j_{\alpha,\downarrow\downarrow})\varphi_i\rangle .
 \label{eq:ionprojection}
\end{equation}
The matrix element includes both spatial integrations for a nonlocal kernel. In the projected tensor product the one-body sum acts as $h_{\alpha1}\otimes I+I\otimes h_{\alpha2}$. Applying \eqref{eq:ionbound} requires the transverse entries and leakage to vanish or to be controlled in the error allowance. For $j_\alpha=S_\alpha\otimes I_{\rm spin}$, the whole block is scalar and this test has zero direct sensitivity. A spatially uniform spin shift can give nonzero $z_{\alpha i}$ but cancels in the difference. For a local longitudinal field $b_\alpha(x)Z$ the difference instead samples
\[
 z_{\alpha1}-z_{\alpha2}
  =\int_{\R^3} b_\alpha(x)\big(|\varphi_1(x)|^2-|\varphi_2(x)|^2\big)\,\dd^3 x .
\]
Thus the complementary $\ket{00},\ket{11}$ pair would probe a missing sum, while a scalar orbital coupling would call for distinct motional or spatial branches. These are conditional matrix elements. A derivation of $j_\alpha$ for an ion, including the CFS many-body lift and the actual field covariance, remains necessary to infer a bound on $\ellmin$ or on a microscopic coupling.

\subsection{A Necessary Macroscopic Rate}

For a balanced macroscopic preparation suppose the intended mechanism gives $R_{\rm M}\le r<1$ by time $T_{\rm M}$. Suppose also that its isolated ensemble contrast is within $\epsilon_{\rm M}$ of $e^{-\Gamma_{\rm M}T_{\rm M}}$. Equation~\eqref{eq:visibilityvariance} then gives
\begin{equation}
 \Gamma_{\rm M}\ge a=
 \frac{[\log(1/(\sqrt r+\epsilon_{\rm M}))]_+}{T_{\rm M}} .
 \label{eq:collapseLower}
\end{equation}
We take $\sqrt r+\epsilon_{\rm M}>0$ since an exact zero is unattainable by a finite exponential rate at finite time. The error enters the logarithm with the opposite sign to the one in \eqref{eq:directbound}. Extra apparatus decoherence outside the proposed mechanism must be accounted for to infer this lower bound on the mechanism alone. If the target is simply residual coherence $\varepsilon$, one may replace $\sqrt r$ by $\varepsilon$. The latter target makes no assertion about outcomes.

On a fixed shape with $\Gamma_{\rm M}=g\,\bar\Gamma_{\rm M}$ and $\Gamma_{\rm Q}=g\,\bar\Gamma_{\rm Q}$, feasibility of the two rate bounds for positive responses and $b>0$ is equivalent to
\begin{equation}
 \frac{a}{\bar\Gamma_{\rm M}}\le g\le\frac{b}{\bar\Gamma_{\rm Q}},
 \qquad
 \frac{\bar\Gamma_{\rm M}}{\bar\Gamma_{\rm Q}}\ge\frac{a}{b}.
 \label{eq:compatibility}
\end{equation}
We allow $g\ge0$. A zero processor response removes its upper constraint. A zero apparatus response cannot meet $a>0$. A zero upper bound forces zero response in that experiment. Even when a permitted interval exists, the trajectory law must still achieve the variance and outcome requirements. In the setting of Theorem~\ref{thm:branchtest} one must check \eqref{eq:stability} independently.

\subsection{Several Probes with an Unknown Covariance}
\label{sec:response}

A fixed covariance shape is often too restrictive. Suppose instead that theory supplies a common real basis of $p$ coupling directions. For each device $j$ let the integrated jumps have the form $J_\alpha^{(j)}=\sum_{k=1}^p w_{\alpha k}G_k^{(j)}$, with known Hermitian matrices $G_k^{(j)}$ and common coefficients $w_{\alpha k}$. Allow an unknown covariance $Q=\sum_\alpha w_\alpha w_\alpha^{\mathsf T}\succeq0$. The premise is a quantitative correspondence between devices. Merely using similar qubits does not establish it.

Each branch rate is $\Tr(A_jQ)$ with $A_j=d_jd_j^{\mathsf T}/2$, where $d_j$ lists the differences of the two branch eigenvalues of $G_k^{(j)}$. The branches must work for the whole modeled family. Leakage slopes in \eqref{eq:leakage} and recovered slopes in \eqref{eq:slope} also have this form. For example, for the latter take the real Gram matrix
\begin{equation}
 (A_j)_{kl}=\frac1d\sum_a\operatorname{Re}\Tr\!\left[
  ((R_aG_k^{(j)}V_L)^\circ)^\dagger (R_aG_l^{(j)}V_L)^\circ\right].
 \label{eq:recovergram}
\end{equation}
A bound on an initial slope needs a controlled short-time extrapolation. For example, if $1-F_e(t)=s t+\epsilon(t)$ with $|\epsilon(t)|\le Kt^2$, an upper bound $u$ on the infidelity implies $s\le u/t+Kt$. Without a remainder bound, dividing a finite-time infidelity by its duration can underestimate the initial slope. The following result assumes such bounds have already been established.

\begin{theorem}[When processor constraints bound an apparatus rate]
\label{thm:response}
Let $A_1,\ldots,A_m$ be real positive semidefinite matrices, $0<b_j<\infty$, and let $h$ be the apparatus eigenvalue-difference vector divided by $\sqrt2$. Over all real $Q\succeq0$ satisfying $\Tr(A_jQ)\le b_j$, the supremum $B$ of $\Gamma_{\rm M}=h^{\mathsf T}Qh$ is finite precisely when
\begin{equation}
 h\perp\bigcap_j\ker A_j .
 \label{eq:separation}
\end{equation}
When finite, the sharp bound has the equivalent forms
\begin{equation}
 B=\max_{x^{\mathsf T}A_jx\le b_j\ \forall j}(h^{\mathsf T}x)^2
  =\min_{\substack{y_j\ge0\\ \sum_j y_jA_j\succeq hh^{\mathsf T}}}
       \sum_j b_jy_j .
 \label{eq:dual}
\end{equation}
An optimizing covariance can be chosen of rank at most one.
\end{theorem}

\begin{proof}
A common null vector $u$ with $h^{\mathsf T}u\ne0$ permits $Q=tuu^{\mathsf T}$ for arbitrarily large $t$. Otherwise restrict to the orthogonal complement of the common kernel. Compression preserves every quantity in the problem. On that space $\sum_j A_j$ is positive definite, so its trace pairing with $Q$ bounds $\Tr Q$ and the feasible set is compact. The zero-dimensional case is immediate.

Given feasible $Q$ with $h^{\mathsf T}Qh>0$, put $x=Qh/\sqrt{h^{\mathsf T}Qh}$. Cauchy--Schwarz in the seminorm of $Q$ gives $xx^{\mathsf T}\preceq Q$, preserving feasibility and achieving the same objective. Conversely $xx^{\mathsf T}$ is feasible for every $x$ in the first maximum. For a zero optimum take $Q=0$.

The last expression is always an upper bound by taking its matrix inequality against $Q$. To see attainment, maximize $h^{\mathsf T}x$ over the ellipsoids in \eqref{eq:dual}. Symmetry gives optimum $s=\sqrt B$. For $h\ne0$ the origin is strictly feasible, so the convex multiplier conditions give $\lambda_j\ge0$ with $h=2Dx_*$, $D=\sum_j\lambda_j A_j$, and $\lambda_j(x_*^{\mathsf T}A_jx_*-b_j)=0$ at a maximizer $x_*$. Thus $s=2x_*^{\mathsf T}Dx_*=2\sum_j\lambda_jb_j$. Cauchy--Schwarz gives $hh^{\mathsf T}\preceq 4(x_*^{\mathsf T}Dx_*)D=2sD$. Taking $y_j=2s\lambda_j$ yields cost $s^2$. For $h=0$ take $y=0$.
\end{proof}

An exact zero constraint can first be imposed by restricting the covariance range to its kernel, since $\Tr(AQ)=\|A^{1/2}Q^{1/2}\|_{\HS}^2$. In the branch-only case \eqref{eq:separation} says simply that the measured contrasts span the apparatus contrast. For a two-direction example choose units with $A_\pm=u_\pm u_\pm^{\mathsf T}$, $u_\pm=(1,\pm1)^{\mathsf T}$ and $h=(1,0)^{\mathsf T}$. The difference test alone permits an arbitrarily strong common mode. Adding the sum test gives
\[
 B=\tfrac14(\sqrt{b_+}+\sqrt{b_-})^2,
\]
since $2x_1=u_+^{\mathsf T}x+u_-^{\mathsf T}x$ and both positive endpoints can be attained simultaneously. This example concerns known responses in a common model. We do not assign these two directions to a real macroscopic apparatus.

If $a>B$, the two requirements exclude the stated response family under the error and preparation assumptions. When $a\le B$, the scalar inequalities are feasible in the unrestricted covariance class, but the maximizing covariance may be unavailable to CFS. Additional microscopic restrictions, such as a fixed spectrum, require a smaller feasible set. To design a further experiment, one can first compute the projection of $h$ onto the common kernel and seek a measured response to that component. More precise measurements of the same blind contrasts cannot make $B$ finite.

\clearpage
\section{Discussion and Conclusion}

The effective calculation starts from operators that depend on a microscopic time lag. In the leading ordered integral of FP, that dependence enters the dissipator through one operator per mode, $J_\alpha=\int M_\alpha$. Even noncommuting lag profiles can give identical processor dynamics. This observation limits what can be learned from measuring a dephasing rate with increasing precision. A temporal scale must affect the integrated operator, an independently measured Hamiltonian, or corrections to the leading evolution to become identifiable.

The variance calculation identifies a different limitation. If the same distribution of fields implements the same linear endpoint maps for three preparations, preserving the two branches precludes strong selection on a balanced input. This remains true for a pointer that varies with the sampled field. The central issue for a microscopic reduction calculation is how the self-consistent coupling changes this three-preparation comparison. A comparison of the laws of the field histories, together with the conditional state updates, would address a question that the density operator alone leaves unresolved.

For an experiment, one should specify candidate matter operators before choosing the longest-lived coherence. The ion memory illustrates why. A long-lived differential spin coherence can constrain a spin gradient while giving no direct information on a scalar orbital coupling. Complementary spin coherences or separated motional states can supply independent responses. On an encoded device the corresponding calculation includes the recovery operation. Applying the resulting bounds to a macroscopic apparatus requires the same covariance in a known common basis and an error estimate over the measurement duration. The effective equations considered here leave those inputs open. No universal incompatibility between CFS and scalable quantum computation follows.

\appendix
\section{Normalization in the Factorized Model}
\label{app:normal}

There are two useful checks on the factors in Sec.~\ref{sec:cfs}. First, setting $u=(t+t')/2$ in \eqref{eq:linear} gives the filter $2M_\alpha(2(t-u))$. Its integral is $J_\alpha$. For commuting scalar branch noise, the characteristic function of a Gaussian phase supplies the factor $1/2$ in \eqref{eq:branchdecay}. Appendix~\ref{app:memory} gives the finite-time version.

Second, suppress the mode index in FKP, Eqs.~(4.10) and (4.19)--(4.20), and set
\begin{equation}
 a(s)=\Delta(2s)+\Delta(-2s),\qquad
 b(s)=\int_{-\infty}^{-s}a(u)\,\dd u .
 \label{eq:aweight}
\end{equation}
The symmetrized $a$ is real and even under their assumptions. Their sign condition ensures $a\ge0$. Since $b'=-a$ and $\int a=\int\Delta$, one has
\[
 \int_\R a(s)b(s)\,\dd s=\tfrac12\left(\int_\R\Delta(s)\,\dd s\right)^2 .
\]
The final displayed dissipative expression on p.~26 of FKP uses $-\int ab\,[N,[N,\rho]]$. This agrees with the factorized specialization of Theorem~\ref{thm:integrated} when the integrated equal-time profile equals $(\int\Delta)N$. This matching is an additional identification, for instance when taking the simple symmetrized profile with free phases suppressed.

There is a notation issue in arXiv:2405.19254v2. Equation~(4.18) uses Greek $\alpha,\beta$ under the square root, whereas the next two displays define Latin $a,b$. If these symbols are identified literally, the jump $\sqrt{ab/2}\,N$ in the $-1/2$ convention of FKP, Theorem~4.1, gives $-\tfrac14 ab[N,[N,\rho]]$ at each lag. The p.~26 expression instead corresponds to $\sqrt{2ab}\,N$ in that convention. We leave the intended symbol identification open. All numerical factors in the main text follow directly from FP, Eq.~(3.22). The measured rates and the equivalent test \eqref{eq:compatibility} are invariant under a common rescaling absorbed into $g$, whereas assigning an absolute strength to a given microscopic kernel requires a fixed convention.

\clearpage
\section{A Sharp Finite-Window Bound for Commuting Noise}
\label{app:memory}

The ordered integral uses the full lag half-plane. To check the effect of finite interrogation time, retain only the linear Gaussian potential \eqref{eq:linear} as a separate stochastic model. Suppose the two branches are eigenvectors at every lag, the deterministic evolution preserves them, and the stationary driving field extends before and after the observation window. Let $m_\alpha(s)$ be the branch eigenvalue difference for $M_\alpha(s)$ and put
\[
 k_\alpha(u)=2m_\alpha(2u),\qquad
 a_\alpha=\int_\R k_\alpha(u)\,\dd u,\qquad
 \Gamma=\tfrac12\sum_\alpha a_\alpha^2.
\]
Assume the filters are real, integrable, square integrable, with summable squared $L^1$ and $L^2$ norms. For a balanced input the random relative phase is Gaussian with coefficient $\int_0^T k_\alpha(t-u)\,\dd t$ against $W_\alpha(u)$. White-noise isometry therefore gives the familiar Gaussian dephasing formula \cite{Vezvaee2024}
\begin{equation}
 \chi(T)=-\log V(T)=\tfrac12\sum_\alpha
 \int_\R\left|\int_0^T k_\alpha(t-u)\,\dd t\right|^2\dd u .
 \label{eq:filter}
\end{equation}
In particular the filter here uses the midpoint in FP, Eq.~(3.21). A lag support $|s|\le L$ gives a filter support of width $L$.

\begin{proposition}[Finite-window correction]
\label{prop:memory}
If each filter is supported in an interval of width at most $w>0$, translate its support into $[0,w]$ and set $F_\alpha(s)=\int_0^s k_\alpha(u)\,\dd u$ in those coordinates. For $T\ge w$,
\begin{equation}
 \boxed{\displaystyle
 \chi(T)=\Gamma(T-w/2)
       +\sum_\alpha\int_0^w (F_\alpha(s)-a_\alpha/2)^2\,\dd s .}
 \label{eq:edge}
\end{equation}
In particular $\chi(T)\ge\Gamma(T-w/2)$ with a sharp coefficient, even for signed filters. If each filter is of one sign then $\chi(T)\le\Gamma T$ as well.
\end{proposition}
\begin{proof}
Translation of a single filter leaves its integral in \eqref{eq:filter} unchanged after translating $u$. For a filter on $[0,w]$ the window covers the full support for length $T-w$ in $u$. The two remaining intervals contribute the partial integrals $F_\alpha$ and $a_\alpha-F_\alpha$. Thus twice the contribution to $\chi$ is
\[
 (T-w)a_\alpha^2+\int_0^w
       \{F_\alpha(s)^2+(a_\alpha-F_\alpha(s))^2\}\,\dd s .
\]
Completing the square gives \eqref{eq:edge}. For a filter of one sign $|F_\alpha-a_\alpha/2|\le|a_\alpha|/2$. For sharpness, place equal masses $a_\alpha/2$ in smooth pulses approaching the two endpoints from inside. The cumulative integral approaches $a_\alpha/2$ on the interior, so the remainder tends to zero. The pulses can be chosen symmetric about the original origin.
\end{proof}

With independent attenuation and a lower visibility bound $v>0$, this model permits the conservative replacement $-\log v/(T-w/2)$ for the rate ceiling in \eqref{eq:directbound} when $T\ge w$ and the discrepancy is zero. The difference $\chi(T_2)-\chi(T_1)$ equals $\Gamma(T_2-T_1)$ for $T_2>T_1\ge w$ for the isolated component. An unknown time-dependent attenuation need not cancel. A signed zero-area filter can have $a_\alpha=0$ and a strictly positive constant contribution $\int_0^w F_\alpha^2$ at every such duration. This is a finite loss of contrast without a long-time slope. It is invisible to \eqref{eq:CFScompact}.

For example, with one rectangular filter of area $a$ and width $w$, $F(s)=as/w$ and $\chi(T)=\Gamma(T-w/3)$ for $T\ge w$. The long-time slope agrees with \eqref{eq:branchdecay}. These statements concern a stationary Gaussian process with commuting branch dynamics. Switching the field off at the endpoints as in the FP energy calculation changes the boundary terms. Higher-order stochastic terms, memory under noncommuting controls and self-consistent feedback are outside this estimate.

\clearpage
\section*{Declarations}

\paragraph{Acknowledgments}
The author thanks the developers of causal fermion systems for making their derivations and technical material publicly available.

\paragraph{Funding}
No external funding was received for this work.

\paragraph{Competing interests}
The author declares no competing interests.

\paragraph{Data availability}
The experimental illustration uses the threshold reported in Fig.~3 of Ref.~\cite{Haffner2005}. No new experimental data were collected.

\paragraph{Code availability}
The accompanying LaTeX source archive includes \texttt{anc/verify.py}, which implements reproducible finite-dimensional checks of selected mathematical formulas.

\paragraph{Use of artificial intelligence}
OpenAI's ChatGPT was used extensively to assist with literature review, mathematical exploration and derivation, computational verification, manuscript drafting, and editorial revision. The author assumes responsibility for the final content and claims of the manuscript.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}